\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Modular inverses with their denominators and balanced products in progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\cW}{\mathcal W}
\newcommand{\e}{\mathrm e}
\newcommand{\cE}{\mathcal E}
\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}

\newcommand{\ff}{\mathfrak}
\newcommand{\cl}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\meas}{\operatorname{meas}}
\begin{document}
\begin{center}
{\LARGE\bfseries Modular inverses with their denominators\\[3pt]
and balanced products in progressions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
How small a box can detect the distribution of the points
$(s/t,\bar s/t,t/Y)$ with $Y<t\le2Y$ and $s$ a unit modulo $t$?
For cubes of side $r$ the mean square over translations of the
error in the count is $\ll Y^{2+o(1)}r^3$. Thus the relative
error tends to zero in mean square down to $r=Y^{-2/3+\epsilon}$
for every fixed $0<\epsilon<2/3$. We give a version for
rectangular boxes with sharp sides.

A second application concerns the products $mn\equiv a\bmod q$
with $MN=x$ and both lengths in $[x^{1/2-\delta},x^{1/2+\delta}]$.
The weight on $n$ is divisor-bounded. On $m$ one may assign
arbitrary signs to $O(x^{1/3-\epsilon})$ intervals, or use
$m^{i\theta}$ for any fixed choice of $|\theta|\le x^{1-\epsilon}$.
We obtain a power saving in the sum of absolute discrepancies over
all $q\le x^{1/2+\delta}$ coprime to a fixed nonzero $a$, for
some $\delta>0$ depending on $\epsilon$. A single variation
condition includes both examples.

The common estimate concerns Kloosterman sums with a different
function of the modulus for each pair of indices. We use a local
spectral large sieve and sum the squared norms of these functions.
In the product problem four affine forms occur on a determinant
surface. Their distinct roots give cancellation in a real integral.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Two counting questions}\label{sec:questions}

\subsect{Keeping the denominator}
For $t\ge2$ and $1\le s<t$ with $(s,t)=1$, write $\bar s$ for
the inverse in the same range. One way to measure the distribution
of modular inverses is to combine the pairs $(s/t,\bar s/t)$ for
many $t$. What happens if the range of $t$ shrinks with the box
in the first two coordinates?

Let $Y\ge2$ and $U,V,T\ge1$. With $\xi,y\in\T$ and
$1\le z\le 2-1/T$, let $C(\xi,y,z)$ count
\begin{equation}\label{eq:box}
 \frac st\in(\xi,\xi+1/U],\qquad
 \frac{\bar s}t\in(y,y+1/V],\qquad
 \frac tY\in(z,z+1/T].
\end{equation}
The first two intervals are taken on the circle. To see the
density in the last coordinate, sum the $\varphi(t)$ choices
at each $t$. The summatory totient estimate gives the leading
density $Y^2z/\zeta(2)$ per unit of $z$.

\begin{thm}\label{th:box}
For $1\le U,V,T\le Y^A$ with $A$ fixed, set
\[
  C_0(z)=\frac{Y^2}{UV\zeta(2)}\int_z^{z+1/T}v\dd v.
\]
Then
\begin{equation}\label{eq:var}
 \int_{1}^{2-1/T}\int_{(\T)^2}|C(\xi,y,z)-C_0(z)|^2
             \dd\xi\dd y\dd z
 \ll \frac{Y^{2+o(1)}}{UVT}\left(1+\frac{T}{\max(U,V)}\right).
\end{equation}
\end{thm}

For a cube of side $r\le1/2$ this gives a mean square relative
error $\ll Y^{-2+o(1)}r^{-3}$. In particular $r=Y^{-2/3+\epsilon}$
suffices for convergence to zero. At $r=Y^{-2/3-\epsilon}$ the
mean count tends to zero, so almost all translates are empty.
This locates the transition up to powers of $Y$. We do not obtain
a limiting law at $r=Y^{-2/3}$. The integral in \eqref{eq:var}
has zero length at $T=1$. The proof will give a weighted result
on a larger space of translates which also covers $T=1$.

\subsect{A weight on one factor}
Let $I_M=(M,2M]$, $I_N=(N,2N]$ with $MN=x$. All sums over
intervals use integer arguments. For weights $\alpha_n,\beta_m$
and a subset $\Omega$ of $I_N\times I_M$, put
\begin{equation}\label{eq:discrepancy}
 D_q(a,\Omega)=\sum_{(n,m)\in\Omega}\alpha_n\beta_m
       \left(\ind_{mn\equiv a\bmod q}
                   -\frac{\ind_{(mn,q)=1}}{\varphi(q)}\right).
\end{equation}
We ask for a bound on the sum of $|D_q|$ when the modulus can
exceed both lengths. Fix $0<\sigma\le1/20$ and set
\begin{equation}\label{eq:lengths}
  \delta=\min(\sigma/6400,1/512000),\qquad
            x^{1/2-\delta}\le M,N\le x^{1/2+\delta}.
\end{equation}
We take $|\alpha_n|\le \tau(n)^B$, $|\beta_m|\le1$, where $B$
is fixed and $\tau$ is the divisor function. The weights may
depend on $x$ and are common to all the moduli. For $\theta\in\R$,
measure the variation after removing a power by
\begin{equation}\label{eq:variation}
 b_m=\beta_m(m/M)^{-i\theta},\qquad
 W=1+\sum_{m,m+1\in I_M}|b_{m+1}-b_m|.
\end{equation}

\begin{thm}\label{th:balanced}
Assume \eqref{eq:lengths} and
\begin{equation}\label{eq:budget}
                       W^2(W+|\theta|)\le x^{1-\sigma}
\end{equation}
for some $\theta$. For any integer $1\le|a|\le x^\delta$ and
subintervals $J_N,J_M$ of $I_N,I_M$, respectively,
\begin{equation}\label{eq:balanced}
    \sum_{\substack{q\le x^{1/2+\delta}\\(q,a)=1}}
        |D_q(a,J_N\times J_M)|\ll x^{1-\delta+o(1)}.
\end{equation}
If $\Omega$ ranges over the subsets closed under decreasing
either coordinate within the dyads, then
\begin{equation}\label{eq:maximal}
  \sum_{q\le x^{1/2+\delta}}
     \max_{\substack{1\le|a|\le x^{\delta/4}\\(q,a)=1}}
     \sup_{\Omega}|D_q(a,\Omega)|\ll x^{1-\delta/4+o(1)} .
\end{equation}
Both estimates are uniform in the indicated data for fixed
$\sigma,B$.
\end{thm}

For $\theta=0$ a function constant on $J$ intervals has $W\le2J$.
Thus $J\ll x^{1/3-\epsilon}$ is allowed on choosing
$\sigma<3\epsilon$. For $\beta_m=m^{i\theta}$ one has $W=1$,
allowing $|\theta|\le x^{1-\epsilon}$ if $\sigma<\epsilon$.
There is no averaging over $\theta$. One can also assign
different complex multipliers of modulus at most one to $J$
pieces of the same power. The condition in that case is implied
by $4J^2(2J+|\theta|)\le x^{1-\sigma}$. The regions in
\eqref{eq:maximal} include $mn\le y_q$.

For an example outside a small additive Fourier norm condition,
take $M=N=\sqrt x$, $J=\lfloor x^{1/4}\rfloor$ consecutive
blocks of equal integer length $L=\lfloor(M-1)/J\rfloor$
inside $I_M$, and give them independent random signs
$\epsilon_j$, $0\le j<J$, setting the remaining values to zero.
Every outcome has $W\le2J+2$ at $\theta=0$. Yet some outcome
satisfies
\begin{equation}\label{eq:random}
 \int_0^1\left|\sum_m\beta_m\e(mv)\right|\dd v\gg\sqrt J.
\end{equation}
Indeed, up to a common phase the polynomial is the product
of $\sum_{l=1}^L\e(lv)$ and $\sum_j\epsilon_j\e(jLv)$.
For fixed $v$ the second factor has second moment $J$ and
fourth moment at most $3J^2$ by pairing signs. Its expected
modulus is at least $\sqrt{J/3}$ by H\"older's inequality.
The first factor has integral of the modulus at least one.
Thus \eqref{eq:random} follows by averaging and exceeds the
threshold $x^{0.0001}$ of \cite[Theorem 1.1]{Slopes}.

The restriction on one weight is substantial. On taking
$\beta_m$ to be the indicator of the primes, each interior
prime contributes two jumps of modulus one for \emph{every}
$\theta$. Hence $W\gg M/\log M$ by the prime number theorem.
In particular Theorem~\ref{th:balanced} leaves the product of
two prime indicators open.

\subsect{Notation}
Write $\e(v)=\exp(2\pi i v)$, $\e_c(v)=\e(v/c)$, and
$n\sim N$ for $n\in I_N$. The same notation for divisibility
and inverses applies to negative integers. Complex conjugation
will be clear from the argument of a bar. A factor $P^{o(1)}$
in a bound allows $C_\epsilon P^\epsilon$ for each $\epsilon>0$.
When auxiliary parameters are polynomially bounded we allow
dependence on the fixed exponent of this bound.

\section{A common estimate and the two uses of it}\label{sec:geometry}

At one denominator the Fourier coefficient of the points in
\eqref{eq:box} at indices $m,n$ is a Kloosterman sum
\[
  S(m,n;c)=\sum_{b\bmod c}^{*}\e_c(mb+n\bar b),
\]
with $c=t$, up to the Fourier sign. If the third frequency
is $k$, the sum over $t$ carries a factor $\e(-kt/(4Y))$.
We use period four in that coordinate to leave room for a cutoff.
Upon dualising the sum of squares in $m,n,k$ the coefficient at
$m,n$ becomes a trigonometric polynomial in $t/(4Y)$. Estimating
each $k$ separately would lose the benefit of orthogonality in
this polynomial.

\subsect{Functions of the modulus}
Let $R\ge1$ be an integer, $\chi$ a Dirichlet character
modulo $R$, $\omega=\pm1$, $M,N\ge1/2$, $B>0$, $T\ge1$.
These lengths are local to the spectral estimate. Put
\[
       Z=\frac{BR}{\sqrt{MN}},\qquad \cP=2+R+M+N+B+T .
\]
For each $m\sim M,n\sim N$ take $F_{mn}$ smooth with support
in a common fixed compact subset of $\R_{>0}$. Set
\[
 \cD=z\frac d{dz},\qquad
 E^2=\sum_{m,n}\sum_{j=0}^3 T^{-2j}
           \int_0^\infty|\cD^jF_{mn}(z)|^2\,\frac{\dd z}z .
\]
\begin{thm}\label{th:KL}
Suppose $Z\ge1$. Then
\begin{align}
 &\sum_{m\sim M,n\sim N}\sum_{(c,R)=1}
       \frac{\chi(c)}{cR}S(m,\omega n\overline{R^2};c)
                                F_{mn}(c/B) \notag\\
 &\qquad\ll_\epsilon\cP^\epsilon E
       \left(T\sqrt{\min(M,N)}+
                  \frac{\sqrt{TMN}}{R}+\ind_{R>1}\sqrt{ZMN}\right).
                                                 \label{eq:KL}
\end{align}
The implied constant also depends on the compact set.
\end{thm}

For instance take $R=1$, $M=N=T=D$, $B=Y$, $D\le Y$.
The cost for $E=1$ is $D^{3/2}Y^{o(1)}$. Restoring the
factor $c$ costs $O(Y)$ on the support. Thus a Fourier
sum of squares up to frequency $D$ in three coordinates
costs $Y^{2+o(1)}D^3$. For $D\approx Y^{2/3}$ its square
root reaches the size of the population. For larger
frequencies the argument for the sharp box uses positivity
of a pair of Fej\'er kernels.

\subsect{A determinant in the product problem}
Suppose two coprime moduli $s,t$ occur when a sum over $n$
is squared. After grouping by the residues $q\ell\bmod n$
with primes $\ell$ in a short range, we have
$s\ell_1-t\ell_2=rn$. Take $su-tv=a$, $1\le u\le t$.
Then $m_1 n\equiv a\bmod s$ gives
$t\ell_2m_1\equiv -ra\equiv rtv\bmod s$. The other modulus
works in the same way. The two integers are of the form
\begin{equation}\label{eq:sketch}
      m_1=\frac{rv+js}{\ell_2},\qquad
      m_2=\frac{ru+kt}{\ell_1}.
\end{equation}
The integers $r,j,k$ are small. A second square gives a
second copy of these two forms on the very same matrix.
The congruences on the entries will account for $R>1$
in Theorem~\ref{th:KL}.

Why keep all three real coordinates? Apart from a small
shift, $v/s=u/t=y$. Each of the forms on the first row is
then $s$ times an affine function of $y$, and each on the
second row is $t$ times such a function. In each row a
power and its conjugate occur together. Consequently the
entire oscillation from $\theta$ is in the single variable
$y$. A smooth weight with derivative parameter $V$ costs
roughly $V,V+|\theta|,V$ in the variables $s/t,u/t,t/Y$.
The square of the main cost in \eqref{eq:KL} is thus governed
by $V^2(V+|\theta|)$. This explains the shape of
\eqref{eq:budget}. We still have to show cancellation in
the integral delivered by the counting estimate. This
requires removing \emph{all} coincidences among the roots
of the four affine functions.

\subsect{Relation to earlier estimates}
For one fixed denominator, Humphries
\cite[Theorem 1.9]{Humphries} estimates the variance over
centres of balls in the two-dimensional torus. Combining
those bounds by Cauchy's inequality alone on an interval of
denominators would introduce a factor comparable to the
number of denominators. We keep track of the Fourier
frequencies in the denominator to handle the cross terms.

Blomer, Risager and Shparlinski \cite[Theorems 1.1 and 1.3,
Section 4]{BRS} study pairs of modular inverses by averaging
Kloosterman sums and reducing two indices to one by Selberg's
identity. Their local spectral large sieve and the argument
behind their Corollary 4.5 guide the proof of \eqref{eq:KL}.
We allow the test to depend jointly on both indices, summing
its squared norms over unit spectral intervals. We also need
a multiplier and two cusps. For local spectral large sieves
see Jutila \cite{Jutila} and Lam
\cite[Theorem 2.5]{Lam}, the latter with volume-normalised
Petersson measure. We give a
geometric proof in the normalisation of Drappeau \cite{Drap}.
For other estimates involving a determinant and variable
weights see Grimmelt and Merikoski \cite{GP,GK}.

For nearly balanced products, Fouvry and Radziwi\l\l{}
\cite[Theorem 1.1]{FRbalance} and Wright
\cite[Theorem 2.2]{WrightII} allow general divisor-bounded
weights with a \SW{} assumption on the longer variable, in
ranges requiring $Q$ to be smaller than the longer length
by a fixed power of $x$. See also Pascadi
\cite[Corollary 1.4]{PascadiFractions} for unbalanced products.
Here $M=N=\sqrt x$ and $Q>\sqrt x$ are allowed together.
Theorem~\ref{th:balanced} uses variation in place of the
additive Fourier norm in \cite[Theorem 1.1]{Slopes}.
The amplification of Duke, Friedlander and Iwaniec \cite{DFIfr}
as described in \cite[Section 1.3]{PascadiFractions} also
underlies the companion work on periodic weights \cite{Tables}.
We repeat the arithmetic change of variables, and give the
additional separation argument for the four roots. No estimate
from either companion work is required.

Sections~\ref{sec:local} and~\ref{sec:spectral} prove
Theorem~\ref{th:KL}. Section~\ref{sec:windows} gives the
application to boxes. The determinant estimate in
Section~\ref{sec:det} and the integral in
Section~\ref{sec:oscillation} are applied to the two squares
in Sections~\ref{sec:amplification} and~\ref{sec:integral}.
Section~\ref{sec:distribution} returns to discrete weights.

\section{A local large sieve at two cusps}\label{sec:local}

We record the local estimate needed to exploit the dependence
of $F_{mn}$ on both $m,n$. Let $\Gamma=\Gamma_0(r)$ with
$r$ a positive integer and Dirichlet multiplier $\chi$ modulo
a divisor of $r$. Write $\chi(-1)=(-1)^\kappa$,
$\kappa\in\{0,1\}$. Take $\ff a=\infty$ with the identity
scaling matrix or $\ff a=1$ with
\[
           \sigma_1=\begin{pmatrix}\sqrt r&0\\
                                  \sqrt r&1/\sqrt r\end{pmatrix}.
\]
Both cusps are singular. We use \cite[Section 4.1.2]{Drap}.
The measure $\dd\varpi$ denotes summation over an orthonormal
basis of weight $\kappa$ Maa\ss{} cusp forms for the unnormalised
hyperbolic measure, together with the continuous spectrum
$\dd t/(4\pi)$ per singular cusp. At spectral parameter
$t_\varpi$ the term of frequency $\omega n$, $n>0$,
in the expansion at $\ff a$ is
\[
  \rho_{\varpi\ff a}(\omega n)W_{\mu,it_\varpi}(4\pi ny)
          \e(\omega nx),\qquad \mu=\omega\kappa/2,\quad \omega=\pm1 ,
\]
in the scaled coordinates with the weight factor removed.
Here $W_{\mu,it}$ is the Whittaker function. For $t_\varpi$
real put
\[
     R_\varpi(\omega n,\ff a)=
     \frac{(1+|t_\varpi|)^\mu\sqrt n}
          {\sqrt{\cosh(\pi t_\varpi)}}\rho_{\varpi\ff a}(\omega n).
\]

\begin{lem}\label{lem:local}
Let $H\ge1$, $N\ge1/2$. For either cusp and either sign,
\begin{equation}\label{eq:local}
 \int_{\substack{H\le|t_\varpi|\le H+1\\t_\varpi\in\R}}
       \left|\sum_{n\sim N}a_n R_\varpi(\omega n,\ff a)\right|^2
       \dd\varpi\ll (H+N/r)\sum_{n\sim N}|a_n|^2 .
\end{equation}
The same bound with $H=1$ holds for $|t_\varpi|\le1$ real.
\end{lem}

\begin{proof}
\subsect{A strip and its translates}
For $G\in C_c^\infty(1/2,1)$ put on the strip
$0\le x<1$ in the scaled coordinates
\[
     g(x+iy)=\sum_{n\sim N}\frac{a_n}{\sqrt n}
                 \e(\omega nx)G(4\pi ny/H).
\]
Periodise at the chosen cusp. Explicitly, with
$j_\kappa(\gamma,z)=\exp(i\kappa\arg(cz+d))$ for bottom
row $(c,d)$, the function in the original coordinates is
\[
 P g(z)=\sum_{\gamma\in\Gamma_{\ff a}\backslash\Gamma}
      \cl{\chi(d_\gamma)}\,
      j_\kappa(\sigma_{\ff a}^{-1}\gamma,z)^{-1}
                  g(\sigma_{\ff a}^{-1}\gamma z).
\]
Here $\Gamma_{\ff a}$ is the stabiliser, $d_\gamma$ is the
lower right entry of $\gamma$, and the summand is well
defined by singularity, periodicity and parity.

At $\infty$ the translates have bottom rows $(rk,d)$ with
$(rk,d)=1$, unique up to sign and left translations.
For the other cusp use
\[
 \sigma_1=n(1)W_r n(1/r),\quad
 n(u)=\begin{pmatrix}1&u\\0&1\end{pmatrix},\qquad
 W_r=\begin{pmatrix}0&-1/\sqrt r\\\sqrt r&0\end{pmatrix}.
\]
The Fricke matrix normalises $\Gamma$. In the scaled coordinates
the conjugated group therefore differs from $\Gamma$ only by a
horizontal translation. After translating the point, the support
condition in both cases is
$|rkz+d|^2\ll yN/H$, $z=x+iy$.

The lattice spanned by $1,rz$ has covolume $ry$. In a disc
of radius $D$ about zero it has $O(1+D^2/(ry))$ primitive
vectors. Indeed, the line of a shortest vector of length
$\lambda_1$ contributes at most two. The other parallel
lattice lines meeting the disc number $O(D\lambda_1/(ry))$,
each with $O(D/\lambda_1)$ points if $D\ge\lambda_1$.
Since $(k,d)=1$, the overlap is $O(1+N/(rH))$.
Cauchy's inequality at each point, unfolding the sum of
squares, and then orthogonality in $x$ give
\begin{equation}\label{eq:strip}
    \|P g\|_2^2\ll
     \left(1+\frac N{rH}\right)\frac1H
        \int |G(v)|^2\,\frac{\dd v}{v^2}\sum_{n\sim N}|a_n|^2 .
\end{equation}

\subsect{One test for a spectral interval}
Let $W^\sharp_{\mu,t}(x)=\sqrt{\cosh(\pi t)}
(1+|t|)^{-\mu} W_{\mu,it}(x)$. For $H$ large we shall find
$G=G_H$ of bounded norm in \eqref{eq:strip} such that
\begin{equation}\label{eq:nonzero}
  \left|\int G_H(v)\cl{W^\sharp_{\mu,t}(Hv)}\,\frac{\dd v}{v^2}\right|
         \gg 1\qquad (|t-H|\le c)
\end{equation}
for an absolute $c>0$. By symmetry in $it$ we may take $t>0$.

For $x,t>0$ one has
\begin{align}
 W_{\mu,it}(x)
   &=\frac{\Gamma(1/2+it+\mu)}{2\pi}\,2^{2it}x^{1/2-it}\notag\\
   &\quad\times\int_{\R}\frac{\exp(-2i\mu\arctan u)}{\sqrt{1+u^2}}
         \exp\big(i(xu/2-t\log(1+u^2))\big)\dd u.                 \label{eq:Wh}
\end{align}
To check this, start with $it$ replaced by $\nu$ of positive
real part. Put $\alpha=1/2+\nu+\mu$, $\beta=1/2+\nu-\mu$.
For $(1+iu)^{-\alpha}(1-iu)^{-\beta}$ the Fourier integral
with phase $\exp(ixu/2)$ is
\[
 \frac{2\pi}{\Gamma(\alpha)}e^{-x/2}(x/2)^{2\nu}
                                        U(\beta,1+2\nu,x).
\]
Indeed, use the two Laplace integrals and Fourier inversion
on the density of the difference of the Laplace variables.
The first variable exceeds the second by $x/2$. Scaling the
second by $x/2$ gives the displayed integral for the confluent
hypergeometric function. Formulas 13.4.4 and 13.14.3 of
\cite{DLMFwh} give \eqref{eq:Wh} on taking the limit.
The tails converge uniformly near $it$ from the right by
one integration by parts against $\exp(ixu/2)$ at fixed $x,t$.

For $t=H+h$, $|h|\le1$, $x=Hv$, the phase with parameter $H$
inside the integral is
\[
     \Phi(u;v)=vu/2-\log(1+u^2),\qquad 1/2\le v\le1 .
\]
Its two critical points $u_\pm=(2\pm\sqrt{4-v^2})/v$ are
uniformly separated and nondegenerate. Outside fixed small
neighbourhoods the cost is $O(H^{-1})$ by integration by
parts, since the amplitude has integrable derivative at
infinity and $\Phi_u$ is bounded away from zero there.
Stationary phase and Stirling's formula yield
\begin{equation}\label{eq:branches}
 W^\sharp_{\mu,H+h}(Hv)=\Omega(H,h)\sum_\pm A_\pm(v,h)
     \exp\big(iH(\Phi(u_\pm;v)-\log v)\big)+O(H^{-1/2})
\end{equation}
with $|\Omega(H,h)|=1$. The smooth amplitudes can be taken to be
\begin{align*}
 A_\pm(v,h)&=\frac{\sqrt{v/2}}
           {\sqrt{(1+u_\pm^2)|\Phi_{uu}(u_\pm;v)|}}\\
 &\quad\times\exp\left(-2i\mu\arctan u_\pm
        -ih\log(v(1+u_\pm^2))+\tfrac{i\pi}4\operatorname{sgn}
                                      \Phi_{uu}(u_\pm;v)\right).
\end{align*}
The derivative in $v$ of the difference of the two phases
is $(u_+-u_-)/2$, bounded away from zero. Take the positive
branch of \eqref{eq:branches} at $h=0$, omitting $\Omega$,
times a fixed nonnegative nonzero cutoff inside $(1/2,1)$
for $G_H$. The other branch contributes $O(1/H)$ to the
integral of the main terms. The matching branch has strictly
positive integral at $h=0$ and remains bounded away from zero
in modulus for $|h|\le c$ by continuity. This proves
\eqref{eq:nonzero}. On bounded intervals of $t$ one can use
finitely many fixed tests by continuity and the fact that the
Whittaker function is not identically zero on an open interval.

\subsect{Unfolding}
The inner product with the form indexed by $\varpi$ is
\[
   \frac{4\pi}H
     \left(\int G_H(v)\cl{W^\sharp_{\mu,t_\varpi}(Hv)}
                              \frac{\dd v}{v^2}\right)
              \sum_{n\sim N}a_n\cl{R_\varpi(\omega n,\ff a)} .
\]
This follows by unfolding and setting $v=4\pi ny/H$.
The same calculation applies to the Eisenstein series,
since the strip integral has compact height support and
the constant term gives zero. Bessel's inequality and
Plancherel, with \eqref{eq:strip} and \eqref{eq:nonzero},
give \eqref{eq:local} on this short interval. A bounded
number of such intervals covers the unit interval, using
nearby values of $H$ for their centres. Conjugating the
$a_n$ as necessary completes the proof.
\end{proof}

\section{Kloosterman sums with varying tests}\label{sec:spectral}

\subsect{One mobile index}
First suppose the first index is $1$. Write $\ell$ for the
second unsigned index, $L\le\ell\le4L$ with $L\ge1/4$.
Let $G_\ell$ be the tests and $E_0$ their norm as in
Theorem~\ref{th:KL}. For $Z_0=BR/\sqrt L\ge1$ we claim
\begin{align}
 &\sum_\ell\sum_{(c,R)=1}\frac{\chi(c)}{cR}
          S(1,\omega\ell\overline{R^2};c)\,G_\ell(c/B)\notag\\
 &\qquad\ll_\epsilon\cP^\epsilon E_0
    \left(\sqrt{T(T+L/R^2)}+\ind_{R>1}\sqrt{Z_0L}\right),         \label{eq:one}
\end{align}
where $\cP$ now includes $L$.

Use \cite[Lemma 4.3]{Drap} at level $r=R^2$ with $s=1$
in that lemma and multiplier $\cl\chi$. The moduli for the
cusps $\infty,1$ are $cR$ with $(c,R)=1$. Conjugation of the
multiplier in the lemma gives
\[
  S_{\infty,1}(1,\omega\ell;cR)
    =\chi(c)\e_{R^2}(\omega\ell) S(\cl{R^2},\omega\ell;c).
\]
Changing the unit variable gives the sum of \eqref{eq:one}.
Absorb $\e_{R^2}(-\omega\ell)$ in the tests.
In the Kuznetsov formula of \cite[Lemma 4.5]{Drap} the test is
\begin{equation}\label{eq:bessel}
   \phi_\ell(w)=G_\ell(W_\ell/w),\qquad
   W_\ell=4\pi\sqrt\ell/(BR)\asymp Z_0^{-1}.
\end{equation}
In particular the argument of the Bessel functions is bounded
on the support. All the transforms below are those of
\cite[(4.9)--(4.19)]{Drap}.

\subsect{The real spectrum above one}
With the coefficients of Lemma~\ref{lem:local}, the product
$\cl{R_\varpi(1,\infty)}R_\varpi(\omega\ell,1)$ carries
the transform $\widetilde\phi_\ell(t)/(1+|t|)^\kappa$ for
$\omega=1$, and $\check\phi_\ell(t)$ for $\omega=-1$,
where $t=t_\varpi$. Indeed the two normalising powers of
$1+|t|$ cancel for the latter sign.
For $H\le|t|\le2H$, $H\ge1$, expand
\[
  J_{\pm2it}(w)=\sum_{j\ge0}
       \frac{(-1)^j(w/2)^{2j\pm2it}}{j!\,\Gamma(1+j\pm2it)}.
\]
Use the analogous expansion without $(-1)^j$ for $I$, and
$K_{2it}=\pi(I_{-2it}-I_{2it})/(2i\sinh(2\pi t))$.
In both cases the normalised transform is a sum of terms
\begin{equation}\label{eq:series}
       b_j(t) (W_\ell/2)^{2j\pm2it}
       \int G_\ell(z)z^{-2j\mp2it}\frac{\dd z}{z},\qquad
                    |b_j(t)|\ll \frac{H^{-1/2}}{(j!)^2}.
\end{equation}
Indeed, $|\Gamma(1+2it)|^{-1}\ll H^{-1/2}e^{\pi|t|}$,
and the remaining factors in the gamma recurrence have
$|u+2it|\ge u$ for $u>0$. The exponential is cancelled by
$1/\sinh(\pi t)$ in the positive transform and by
$\cosh(\pi t)/\sinh(2\pi t)$ in the negative transform.
The factor $t^\kappa$ in the positive transform is covered
by the normalisation. The series are absolutely integrable
on the support.

To separate the variable $t$ in each coefficient, fix a sign of
$t$ and divide the dyad into unit intervals $J$, allowing one
shorter interval. Write $t=t_J+v$ with $t_J$ a centre.
Remove $(W_\ell/2)^{\pm 2it_J}$. Up to a common factor of
modulus one depending only on $v,Z_0$, the remaining function is
\[
       \exp(\pm i v\log(\ell/L))
       \int G_\ell(z)z^{-2j\mp2i(t_J+v)}\frac{\dd z}{z}.
\]
Multiply by a smooth cutoff supported in $(-2,2)$ and equal to
one for $|v|\le1$. Expand in a Fourier series of period four
with coefficients $a_{\ell,J,k}$, $k\in\Z$. We have
\begin{equation}\label{eq:planch}
    \sum_{\ell,J}|a_{\ell,J,k}|^2
       \ll \frac{C^{2j+2}}{(1+|k|)^4}
               \min(1,(T/H)^6)E_0^2 .
\end{equation}
Indeed, integrate twice by parts in $v$ for $k\ne0$, then
apply Cauchy's inequality on the interval of length four.
The derivatives produce bounded powers of $\log z$ and
$\log(\ell/L)$. The enlarged intervals have bounded overlap.
Plancherel in $\log z$ gives the bound without $(T/H)^6$.
For $H\ge8$ we may also use three derivatives in $\log z$
since $|t_J+v|\gg H$, absorbing powers of $j$ in $C^{2j+2}$.
For $1\le H<8$ adjust the constant.

For fixed $j,k$, the factor depending on $t$ alone has size
$\ll H^{-1/2}/(j!)^2$ on $J$. The factor depending on
$\ell$ alone has size $\le C^{2j}|a_{\ell,J,k}|$.
Cauchy's inequality in the spectral measure restricted to $J$
and Lemma~\ref{lem:local} at the two cusps give a bound
\[
  \ll \frac{C^{2j}}{(j!)^2}
                   (H+L/R^2)^{1/2}\Big(\sum_\ell|a_{\ell,J,k}|^2\Big)^{1/2}.
\]
Here the index $1$ costs $O(\sqrt H)$, cancelling the
$H^{-1/2}$ in \eqref{eq:series}. The range of $\ell$ takes
only a bounded number of dyads. By Cauchy's inequality over
$O(H)$ intervals, \eqref{eq:planch}, and summation over $j,k$,
we obtain
\[
             \ll \sqrt{H(H+L/R^2)}
                       \min(1,(T/H)^3)E_0 .
\]
Summing the dyads gives the first term of \eqref{eq:one}.

\subsect{Small parameters and the holomorphic spectrum}
For $|t|\le1$ real or $t$ purely imaginary with $|t|\le1/4$,
the original transforms of \cite[(4.10),(4.11)]{Drap}
and their derivatives along the segment are
\[
   \ll (1+\log(2+Z_0))^2(1+Z_0^{2|\operatorname{Im}t|})
                                 \|G_\ell\|_{L^2(\dd z/z)} .
\]
Indeed in the $J,I$ series the only zero of a hyperbolic sine
denominator on these segments is at zero. The numerator also
vanishes there, using the factor $t$ at odd weight for the
positive sign. To divide by $t$, integrate the derivative of
the numerator on the segment from zero to $t$. Up to two
derivatives of the series cost the displayed logarithms by
\eqref{eq:bessel}. The gamma arguments have real part at least
$j+1/2$, so the series including powers of $j$ and $\log(2+j)$
are bounded by convergent factorial sums. Selberg's bound
$|\operatorname{Im}t_\varpi|\le1/4$ suffices here
\cite[Section 4.1.2]{Drap}.

Apply the fundamental theorem of calculus along each segment
to separate the coefficient sequence in $\ell$ from the spectral
parameter. For a fixed derivative evaluation point, restrict
the spectrum to the part of the segment beyond this point.
Cauchy's inequality and \cite[Proposition 4.7]{Drap} at height
one bound these terms and the initial value by
$\ll_\epsilon\cP^\epsilon\sqrt{Z_0 L}\,E_0$ in total.
Indeed, writing $q_0$ for the multiplier modulus, the factor
$q_0^{1/2}\mu(\ff a)$ of that proposition is at most
$R^{1/2}/R^2$ at both cusps. All normalising powers of
$1+|t|$ are bounded above and below. For $R=1$ there is no
exceptional spectrum \cite[Section 4.3]{BRS}, and the same
argument costs only $\ll_\epsilon\cP^\epsilon\sqrt{1+L}\,E_0$.

For the positive sign the holomorphic transform at weight
$k>\kappa$ is bounded by $C^k\|G_\ell\|_2/(k-1)!$ by the
series for $J_{k-1}$. Apply the holomorphic part of
\cite[Proposition 4.7]{Drap} at height $k$ at both cusps.
The product of the square roots of the two bounds, apart from
the coefficient norm and $\cP^\epsilon$, is
$O((k+1)(k+\sqrt L))$. Summation against the factorial bound
costs $\ll_\epsilon\cP^\epsilon\sqrt L\,E_0$. This proves
\eqref{eq:one}.

\subsect{Restoring the first index}
By Selberg's identity as in \cite[Section 4.1]{BRS},
\[
 S(m,\omega n\overline{R^2};c)
      =\sum_{d\mid(m,n,c)}d\,S(1,\omega(mn/d^2)\overline{R^2};c/d).
\]
The inverse reduces modulo $c/d$ since $(c,R)=1$.
Set $c=dc'$, cancelling the factor $d$ against the denominator.
For $d\le2\min(M,N)$ coprime to $R$ use
\[
  L=MN/d^2,\quad B'=B/d,\qquad
  G_{d,\ell}=\sum_{\substack{m\sim M,n\sim N\\ d\mid m,n,\ mn=d^2\ell}}F_{mn}.
\]
Then $L\ge1/4$ and $B'R/\sqrt L=Z$. The character contributes
a factor $\chi(d)$ of modulus one. For each $d,\ell$ there
are at most $\tau(\ell)$ pairs, and each original pair occurs
for at most $\tau((m,n))$ values of $d$. Thus the corresponding
norms satisfy $\sum_d E_d^2\ll_\epsilon\cP^\epsilon E^2$.
Sum \eqref{eq:one} by Cauchy's inequality in $d$, using
\[
 \sum_{d\le2\min(M,N)}
    \left(T^2+\frac{TMN}{d^2R^2}+\ind_{R>1}\frac{ZMN}{d^2}\right)
   \ll T^2\min(M,N)+\frac{TMN}{R^2}+\ind_{R>1}ZMN .
\]
This completes the proof of Theorem~\ref{th:KL}.

\section{Sharp boxes by translation}\label{sec:windows}

To avoid a sharp external cutoff in $t$, work on
$\cT=(\T)^2\times(\R/4\Z)$ with normalised Haar measure.
Fix $g\in C_c^\infty(0,4)$ nonnegative and equal to one on
$[1,2]$. Put
\[
  \mu=\sum_{t\ge1}g(t/Y)
           \sum_{s\bmod t}^{*}\delta_{(s/t,\bar s/t,t/Y)},\qquad
  \nu=\mu-\frac{Y^2}{\zeta(2)}zg(z)\dd\xi\dd y\dd z .
\]
In this density the last differential is Lebesgue measure
of total mass four. Use the pair $(0,0)$ for $t=1$.
Write $\wh\nu(m,n,k)$ for the integral against
$\e(-m\xi-ny-kz/4)$.

\begin{lem}\label{lem:low}
For $M,N,H\ge1$ of polynomial size in $Y$,
\begin{equation}\label{eq:mass}
 \sum_{|m|\le M,\, |n|\le N,\, |k|\le H} |\wh\nu(m,n,k)|^2
       \ll Y^{2+o(1)}(HMN+H^2\min(M,N)).
\end{equation}
\end{lem}

\begin{proof}
\subsect{The range $MN\le Y^2$}
For $mn\ne0$, split into signs and dyads $|m|\sim M_1$,
$|n|\sim N_1$ with $M_1\le M$, $N_1\le N$. Dualise with
coefficients $a_{mnk}$ whose squared moduli sum to one.
The functions for Theorem~\ref{th:KL} are
\[
          F_{mn}(z)=z g(z)\sum_{|k|\le H}a_{mnk}\e(-kz/4).
\]
With $T=H$ we have $E\ll1$ by Parseval on the circle of
length four, also after up to three normalised derivatives.
Simultaneous negation of the indices leaves $S$ unchanged.
Take $R=1,B=Y$, so $Z=Y/\sqrt{M_1N_1}\ge1$.
The dual sum is bounded by
\[
          Y^{1+o(1)}(H\sqrt{\min(M_1,N_1)}+\sqrt{HM_1 N_1}).
\]
Indeed $Y$ restores the desired test from $F_{mn}(t/Y)/t$.
Square this estimate and add over the dyads.

On the axis $m=0,n\ne0$ the Ramanujan sum bound gives
$\sum_{t\ll Y}(n,t)\ll Y\tau(|n|)$ for each $k$.
The other axis is identical. For $m=n=0$ dualise in $k$
with coefficients of norm one. The function
$h(z)=g(z)\sum_{|k|\le H}a_k\e(-kz/4)$ has derivative of
$L^1$ norm $O(H)$ by Cauchy's inequality and Parseval.
Partial summation using
$\sum_{t\le v}\varphi(t)=v^2/(2\zeta(2))+O(v\log(2v))$
for $v\ge1$ gives $O(YH\log(2Y))$, as required after
squaring. This includes the origin.

\subsect{The remaining frequencies}
Suppose $MN>Y^2$. Choose integers $A_1\le M,A_2\le N$
with $Y^2/4\le A_1A_2\le Y^2$, by rounding down
$\min(M,Y^2)$ and $Y^2/\min(M,Y^2)$. The preceding estimate
and the mass at the origin give
\[
       \sum_{|m|\le A_1,\,|n|\le A_2}|\wh\mu(m,n,0)|^2
                                      \ll Y^{4+o(1)} .
\]
With weights $(1-|m|/A_1)_+(1-|n|/A_2)_+$ the sum cannot
increase on translating the three indices by any integer
vector. Indeed, expand the square as a double integral
against $\mu\otimes\mu$. The two Fej\'er kernels are
nonnegative, and translation only multiplies the integrand
by a phase. This use of positivity is the reason to restore
the smooth density before translating.

Thus at any fixed $k$ each translated rectangle of
half-widths $A_1/2,A_2/2$ with integral centre contributes
$\ll Y^{4+o(1)}$. Cover the indices by $O(MN/Y^2)$ such
rectangles per $k$. The resulting bound is
$O(Y^{2+o(1)}HMN)$. Returning to $\nu$ changes only
$m=n=0$, already estimated separately.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:box}]
For an interval product $\cB$ as in \eqref{eq:box} based
at zero, use Parseval on the function $w\mapsto\nu(w+\cB)$
over $\cT$. On dyads of $1+|m|,1+|n|,1+|k|$ of sizes $M,N,H$
respectively, multiply the bound \eqref{eq:mass} by at most
\[
   \ll(UVT)^{-2}
     \min(1,U/M)^2\min(1,V/N)^2\min(1,T/H)^2 .
\]
These are the squared Fourier factors of the three sharp
intervals. The two terms in \eqref{eq:mass} give at most
$Y^{2+o(1)}(UVT)^{-2}(TUV+T^2\min(U,V))$ per dyad.
One may stop at $Y^C$ for $C$ sufficiently large in terms
of $A$. Indeed $|\wh\nu|\ll Y^2$ and the squared Fourier
coefficients of an interval have tail $O(Y^{-C})$
past this point. Summing the remaining logarithmically
many dyads proves the asserted bound on the full torus.
Restrict to the translates with third interval inside
$[1,2]$, where $\nu(w+\cB)=C(\xi,y,z)-C_0(z)$, and
absorb the factor four in the measure.
\end{proof}

\begin{cor}\label{cor:ball}
Let $Y^{-A}\le r\le1/2$ with $A$ fixed, and let $B_r(w)$
be the ball about $w$ in the flat product metric of $\cT$.
Then
\[
  \int_{1+r}^{2-r}\int_{(\T)^2}
       |\nu(B_r(\xi,y,z))|^2\,\dd\xi\dd y\dd z
                  \ll Y^{2+o(1)}r^3 .
\]
On these centres the reference in $\nu$ is the integral of the
density of Theorem~\ref{th:box} over the ball.
\end{cor}

\begin{proof}
A three-dimensional ball has Fourier coefficient at a vector
of length $D$ bounded by $O(r^3(1+rD)^{-2})$. Indeed, after
rotation integrate the quadratic slice area
$\pi(r^2-u^2)$ for $|u|\le r$ twice by parts when $rD>1$.
Use \eqref{eq:mass} on cubes of frequencies up to $D$, which
cost $O(Y^{2+o(1)}D^3)$ for $D\ge1$. The sum over dyadic
$D$ after multiplication by $r^6(1+rD)^{-4}$ is
$O(Y^{2+o(1)}r^3)$, counting small frequencies in the first
dyad. Beyond a large fixed power of $Y$, the trivial Fourier
bound $O(Y^2)$ for the measure and the same decay suffice.
Restriction of the centres finishes the proof.
\end{proof}

\section{Counting matrices with congruence restrictions}\label{sec:det}

In the product problem the modulus of a Kloosterman sum
also controls the residue of an entire matrix. We need
an estimate in which the derivatives in the three real
coordinates can have different sizes.

\begin{prop}\label{prop:matrices}
Let $a\ne0$, $|a|\mid K$, $Y\ge2$, $1\le U\le V$, $1\le H\le Y$,
with $a,K$ integers, $K>0$. Assume the parameters are
polynomially bounded in $Y$ and $|a|UV\le Y^{2-\rho}$ with
fixed $\rho>0$. For each matrix $B\bmod K$, let
$W_B(\xi,y,z)$ be smooth with support in a fixed compact
subset of $\R^2\times\R_{>0}$, zero unless $(B_{21},a)=1$,
with
\[
  \|\partial_\xi^i\partial_y^j\partial_z^k W_B\|_\infty
                                      \ll_{i,j,k} U^{i+k} V^j .
\]
Put $c_K=\prod_{p\nmid K}(1-p^{-2})$. With
$A=\left(\begin{smallmatrix}s&v\\t&u\end{smallmatrix}\right)$
integral, one has
\begin{align}
 &\sum_{\det A=a,\, t>0} W_{A\bmod K}(s/t,u/t,t/Y)
    =\frac{c_K Y^2}{K^3}
       \sum_{\substack{B\bmod K\\ \det B\equiv a\bmod K}}
                  \int W_B(\xi,y,z)\,z\dd\xi\dd y\dd z\notag\\
 &\quad + O_\rho\left(Y^{2+o(1)}
       \left[H^{-1}+H^2 K^3
              \left(\frac{U\sqrt V}{Y}+\frac{(UV)^{1/4}}{\sqrt Y}\right)\right]\right).
                                                                    \label{eq:mat}
\end{align}
For any fixed power loss the estimate uses only finitely
many of the derivative constants.
\end{prop}

\begin{proof}
\subsect{Completion}
Write $t=h b$ with $h\mid K^\infty$ and $(b,K)=1$, so
$h$ contains the full prime powers of $t$ at primes dividing $K$.
We may restrict to $(h,a)=1$. For any fixed $\epsilon>0$,
\begin{equation}\label{eq:smoothdiv}
    \sum_{h\mid K^\infty}h^{-\epsilon}
       =\prod_{p\mid K}(1-p^{-\epsilon})^{-1}=Y^{o(1)}
\end{equation}
since $K$ has $o(\log Y)$ distinct prime divisors.
Thus $h>H$ occurs for $\ll Y^{1+o(1)}/H$ values of $t$,
using $h^{-1}\le H^{-1+\epsilon}h^{-\epsilon}$ in the
count and allowing arbitrarily small $\epsilon$.
For each such $t$, $su\equiv a\bmod t$ with $t$ coprime to
$a$ gives $O(Y)$ pairs $s,u$ in the support. Discard these
terms.

Fix $h\le H$ and write $R=hK$. For $b_0\bmod R$ invertible,
and $s_0,u_0\bmod R$ with $s_0u_0\equiv a\bmod h$, set
\[
         B(s_0,u_0,b_0)=
  \begin{pmatrix}s_0&((s_0u_0-a)/h)\bar b_0\\h b_0&u_0\end{pmatrix}\bmod K .
\]
The quotient is well defined modulo $K$. Write
\begin{align*}
 F_{B,m,n}(z)&=\frac1{K^2}\int_{\R^2}W_B(\xi,y,z)
                    \e(-(m\xi+ny)/K)\dd\xi\dd y,\\
 D_{b_0,m,n}(z)&=
  \sum_{\substack{s_0,u_0\bmod R\\s_0u_0\equiv a\bmod h}}
         \e_R(\bar b_0(ms_0+nu_0)) F_{B(s_0,u_0,b_0),m,n}(z).
\end{align*}
At this $t$ the contribution to the left of \eqref{eq:mat}
is exactly
\begin{equation}\label{eq:poisson}
        \sum_{m,n\in\Z}
              S(m,a n\overline{R^2};b)\,D_{b\bmod R,m,n}(t/Y).
\end{equation}
Indeed, adding $Kt$ to $s$ or $u$ preserves the entire
matrix modulo $K$, since $v=(su-a)/t$. Periodise the first
two coordinates with period $K$ and sum over $s,u\bmod Kt$
with $su\equiv a\bmod t$. Since $Kt=Rb$ and $(R,b)=1$,
the part of the phase modulo $R$ gives the displayed $D$.
The part modulo $b$ gives $S(m\bar R,an\bar R;b)$, equal
to the sum in \eqref{eq:poisson} by changing the unit variable.

\subsect{Zero frequency}
For each $B$ of determinant $a\bmod K$ with $B_{21}=t\bmod K$,
there are $h$ lifts to $(s_0,u_0)\bmod R$. To see this,
choose any of the $h$ lifts of $s$. At $p\mid h$ it is a
unit since $p\mid K$ and $(a,h)=1$. Therefore
\[
             s_0u_0\equiv a+h b_0 B_{12}\pmod{hK}
\]
fixes $u_0$ uniquely at these primes, compatibly with $B_{22}$.
At other primes $u_0$ is already specified. It follows that
$m=n=0$ contributes
\[
       \frac{\varphi(b)}b\,\frac{t}{K^2}
                   \sum_{B}\int W_B(\xi,y,t/Y)\dd\xi\dd y
\]
with the two restrictions just given on $B$.
For fixed $t\bmod K$ the number of such matrices is at most
$K^2$. Indeed with $d=(t,K)$ one first requires $su\equiv a\bmod d$
and then has $d$ choices of $v\bmod K$. Here $(d,a)=1$.

Restore $h>H$ at the previous cost. Expand
$\varphi(b)/b=\sum_{e\mid t,\,(e,K)=1}\mu(e)/e$.
For each $B$ and $e$, $t$ lies in one residue class modulo
$Ke$. Summation of $t\int W_B(\xi,y,t/Y)\dd\xi\dd y$ on
this class gives the integral with factor $Y^2/(Ke)$ and
weight $z$, with error $O(YU)$ by the derivative in $z$.
Summing gives the main term of \eqref{eq:mat} with total
error $O(Y K U\log(2Y))$, including the tail of
$\sum_{(e,K)=1}\mu(e)/e^2$ beyond the support.

\subsect{A square norm for all tests}
Expand $D_{b_0,m,n}=\sum_{\chi\bmod R}\chi(b_0)D_{\chi,m,n}$
by character orthogonality with normalised coefficients.
Then
\begin{equation}\label{eq:testnorm}
 \sum_{\chi}\sum_{m,n\in\Z}\sum_{j=0}^3 U^{-2j}
                   \int|\cD^j D_{\chi,m,n}(z)|^2\,\frac{\dd z}z
                      \ll h^3 .
\end{equation}
First use Parseval in $b_0$, replacing the sum over characters
by the average over the units. Fix $b_0$ and sort $m,n$
by their residues $i,l\bmod R$. The phase in $D$ now depends
only on $i,l$. The sum of the $W_B$ with these phases has
its Fourier transform sampled on a translate of $h\Z^2$,
since $R/K=h$. The sum of its squared samples is bounded
by a constant times its squared $L^2$ norm. Indeed modulate
to remove the translate, enlarge the grid to $\Z^2$ and
periodise with period one in each variable. The support
has bounded overlap under these translations, so Parseval
gives the assertion.
Now sum over $i,l$ using orthogonality modulo $R$.
With the factor $K^{-4}$ from the squared Fourier
normalisation the cost is
\[
   \ll K^{-4} R^2 \#\{s_0,u_0\bmod R:s_0u_0\equiv a\bmod h\}
        \le K^{-4} R^4/h=h^3 .
\]
Here we used $(h,a)=1$. This argument applies also to the
normalised derivatives in $z$ and proves \eqref{eq:testnorm}.

By repeated integration by parts in $F$ we may keep
$|m|\le K U Y^\epsilon$, $|n|\le K V Y^\epsilon$
with error $O(Y^{-10})$. We take $\epsilon$ arbitrarily
small compared with $\rho$. All multiplicities and
parameter sizes have fixed polynomial bounds.

\subsect{The axes}
For $m=0,n\ne0$ the Ramanujan sum has modulus at most
$(b,n)$ since $(a,b)=1$. Moreover
$\sum_{b\asymp Y/h}(b,n)\ll (Y/h)\tau(|n|)$.
The one-dimensional inequality
$\|f\|_\infty^2\ll\|f\|_2\|\cD f\|_2$ in $\log z$ and
\eqref{eq:testnorm} give
$\sum_{\chi,m,n}\|D_{\chi,m,n}\|_\infty^2\ll U h^3$.
Thus Cauchy's inequality bounds the axis at fixed $h$ by
\[
          \frac{Y^{1+o(1)}}h\,(R K V)^{1/2}(U h^3)^{1/2}
                  =Y^{1+o(1)} K h\sqrt{UV}.
\]
The other axis satisfies the same bound since $U\le V$.

\subsect{The two nonzero indices}
On dyads $|m|\sim M, |n|\sim N$ and for fixed signs,
apply Theorem~\ref{th:KL} with lengths $M,|a|N$ using only
multiples of $|a|$ at the second index. The parameters are
$B=Y/h,T=U$ and $Z=YK/\sqrt{|a|MN}\ge1$ by the margin
$\rho$. In \eqref{eq:poisson} the denominator $bR$ is absent.
Restore it by multiplying the function by $z$ and the
result by $YK$, since $z=bh/Y$. The norm bound
\eqref{eq:testnorm} changes by a constant factor at most.
The sum of the norms over characters is $\ll R^{1/2}h^{3/2}$.
Using the cutoffs on $M,N$, the total cost per $h$ is at most
\[
 Y^{1+o(1)}K^{3/2}h^2
    \left(
      U\sqrt{KU}+\sqrt{|a|}\,U\sqrt V+
      \sqrt Y\,K |a|^{1/4}(UV)^{1/4}
    \right).
\]
Since $|a|\le K$, $U\le V$ and $h\le H$, this gives
\eqref{eq:mat}, including the axes and the zero frequency.
There are $Y^{o(1)}$ choices of $h$ by \eqref{eq:smoothdiv}.
\end{proof}

\section{Four distinct roots in a real integral}\label{sec:oscillation}

We turn to Theorem~\ref{th:balanced}. Fix the parameters
\begin{equation}\label{eq:scales}
       X=\sqrt x,\qquad \lambda=\min(\sigma/200,1/16000),\qquad
       \eta=\lambda/16=2\delta,\qquad P_0=X^{650\lambda}.
\end{equation}
In particular $\lambda\le1/16000$. All losses $X^{o(1)}$
allow constants depending on these fixed exponents.
Use $\wh F(\xi)=\int F(w)\e(-\xi w)\dd w$.

To see the role of distinct roots, imagine that the four
normalised arguments in \eqref{eq:sketch} and its second
copy are $e^p A_1(y),e^p A_2(y),e^q A_3(y),e^q A_4(y)$.
With frequencies $\xi,-\xi,-\xi,\xi$ in logarithmic
coordinates the entire oscillation disappears if $A_1,A_3$
are proportional and $A_2,A_4$ are proportional. In the
absence of coincidences one can exploit a single high
frequency without summing the absolute Fourier coefficients.

\begin{lem}\label{lem:osc}
Let $A_i(y)$, $1\le i\le4$, be nonconstant real affine
functions with roots $-c_i$ satisfying
\[
           |c_i|\ll X^{2.125\lambda},\qquad
           |c_i-c_j|\gg X^{-2.25\lambda}\quad(i\ne j).
\]
Let $W(p,q,y)$ be smooth, supported in a fixed box and where
all $A_i(y)>0$, with derivatives of total order $h\le5$
bounded by $O(X^{23h\lambda})$. Let $F_i\in L^2(\R)$ have
norm at most one and integrable Fourier transforms, using
the continuous representatives. Suppose that at least one
$\wh F_i$ vanishes for $|\xi|<P_0$. With $p_1=p_2=p$ and
$p_3=p_4=q$,
\begin{equation}\label{eq:osc}
 \left|\int W(p,q,y)\prod_{i=1}^4 F_i(p_i+\log A_i(y))\,
                         \dd p\dd q\dd y\right|
                 \ll X^{-35\lambda}.
\end{equation}
\end{lem}

\begin{proof}
After Fourier inversion the $y$ phase, up to a constant,
is $P(y)=\sum_i \xi_i\log |y+c_i|$. Write
\[
     P'(y)=p_*(y)/D(y),\quad D(y)=\prod_i(y+c_i),\quad
     p_*(y)=\sum_i \xi_i\prod_{j\ne i}(y+c_j).
\]
If $|\xi_i|\ge P_0$, evaluate $p_*$ at $-c_i$.
The product of the three separations is $\gg X^{-6.75\lambda}$
and evaluation costs at most $O(X^{6.375\lambda})$ times the
largest coefficient in absolute value. Thus
\[
         \max_j|[y^j]p_*|\gg X^{(650-13.125)\lambda}.
\]
On the fixed box $|D|\ll X^{8.5\lambda}$, so
\begin{equation}\label{eq:sublevel}
   \meas\{y:|P'(y)|\le X^{150\lambda}\}
         \ll X^{(150+8.5+13.125-650)\lambda/3}\ll X^{-159\lambda}.
\end{equation}
Indeed, from a set of measure $v$ where a cubic has modulus
at most $B$, choose four points at mutual distance at least
$v/8$. Lagrange interpolation gives all coefficients
$O(B/v^3)$ on a fixed interval. This also covers lower degrees.

The complement splits into a bounded number of intervals on
which $P'$ is monotone, by cutting at the poles, roots of
$p_*\pm X^{150\lambda}D$ and zeros of the numerator of $P''$.
The first derivative estimate there costs $O(X^{-150\lambda})$
times the supremum and total variation of the amplitude.
First integrate by parts zero or two times in $p$ and in $q$
according to the sizes of their frequencies. Then apply the
last estimate and \eqref{eq:sublevel} at fixed $p,q$. At most
five derivatives are used. The Fourier kernel is bounded by
\[
    \ll X^{(5\cdot23-150)\lambda}
          (1+|\xi_1+\xi_2|)^{-2}(1+|\xi_3+\xi_4|)^{-2}.
\]
For each pair the convolution of the two absolute Fourier
transforms is bounded by one by Cauchy's inequality and
Plancherel. Integration gives \eqref{eq:osc}.
\end{proof}

We apply this lemma to the following uncentred estimate.
Low frequencies will be put back in Section~\ref{sec:distribution}.

\begin{prop}\label{prop:high}
Let $X^{1-\eta}\le M,N,Q\le X^{1+\eta}$, $MN=X^2$,
$1\le|a|\le X^\eta$, and $|\alpha_n|\le X^{o(1)}$.
On $1/2\le u\le3$ let
\[
   f(u)=u^{i\theta}b(u),\qquad |b^{(j)}(u)|\ll_j V^j\quad(j\ge0),
   \qquad V\ge1,\qquad V^2(V+|\theta|)\le X^{2-340\lambda}.
\]
Suppose $f(e^w)$ on this range extends to $F\in L^2(\R)$
with $\|F\|_2\ll1$, $\wh F\in L^1$ and
\begin{equation}\label{eq:small}
              \int_{|\xi|<P_0}|\wh F(\xi)|\dd\xi\ll X^{-40\lambda}.
\end{equation}
For $\beta_m=f(m/M)$ and arbitrary subintervals of the
two dyads,
\begin{equation}\label{eq:raw}
    \sum_{\substack{q\sim Q\\(q,a)=1}}
      \left|\sum_{\substack{n\in J_N,\ m\in J_M\\mn\equiv a\bmod q}}
                  \alpha_n\beta_m\right|
                 \ll x X^{-\lambda/8+o(1)} .
\end{equation}
For each fixed power loss, the implied constant can depend
on finitely many of the derivative bounds, and on the
constants in the $L^2$ and low frequency conditions.
\end{prop}

\section{Amplification and the six possible coincidences}\label{sec:amplification}

We now prove Proposition~\ref{prop:high}. Set
\[
           L=X^\lambda,\qquad R_0=4LQ/N,\qquad H=1+M/Q.
\]
Let $S$ be the sum in \eqref{eq:raw} with the absolute
values realised by coefficients $\gamma_q$, $|\gamma_q|\le1$.

\subsect{First square}
For each $n$ average over primes $\ell\sim L$ coprime
to $n$. Their number is $L^{1+o(1)}$ uniformly by the
prime number theorem, since only $O_\lambda(1)$ primes
of this size divide $n$. Group by $q\ell\bmod n$.
Cauchy's inequality over $n$ and that residue gives
\begin{align}
 |S|^2&\ll N^2 L^{-2} X^{o(1)}\cW,\notag\\
 \cW&=\sum_{n\in J_N}\sum_{b\bmod n}\left|
 \sum_{\substack{q\sim Q,\ \ell\sim L\ \mathrm{prime}\\
                 (q,a)=(q\ell,n)=1\\q\ell\equiv b\bmod n}}
 \gamma_q\!\!\!\sum_{\substack{m\in J_M\\mn\equiv a\bmod q}}
                                        \beta_m\right|^2.         \label{eq:first}
\end{align}
The innermost sum has $O(H)$ terms. The diagonal
$q_1\ell_1=q_2\ell_2$ costs $NQLH^2 X^{o(1)}$ in $\cW$,
by counting divisors of $q_1\ell_1$. Otherwise $n$
divides a nonzero difference so has $X^{o(1)}$ choices.
We discard $\ell_1=\ell_2$ or $(q_1q_2,\ell_1\ell_2)>1$
at cost $Q^2 L H^2 X^{o(1)}$, using $O(Q/L)$ choices
for any $q_i$ required to be a multiple of $\ell_j$.

\subsect{Exact change of variables}
Write $q_1=gs$, $q_2=gt$, with $(s,t)=1$, and
put $Y=Q/g$. The remaining terms satisfy
\begin{align}
    s,t\sim Y,\quad (gst,a)=1,\quad
    s\ell_1-t\ell_2=rn,\qquad 0<g|r|\le R_0.                     \label{eq:n}
\end{align}
Here $(g,n)=1$ allows division by $g$.
The two terms on the left of the relation are coprime,
so $(rn,st\ell_1\ell_2)=1$. Define $u,v$ by
\begin{equation}\label{eq:A}
          A=\begin{pmatrix}s&v\\t&u\end{pmatrix},\qquad
                   su-tv=a,\qquad 1\le u\le t .
\end{equation}
This pair is unique, and $|v|\ll Y$.
Reduction modulo $s$ and $t$ gives the expressions
in \eqref{eq:sketch}. For instance,
$r a\equiv -r t v\equiv -t\ell_2 m_1\bmod s$.
We have
\begin{align}
   |j|,|k|&\ll LM g/Q + R_0/g\ll X^{2.125\lambda},              \label{eq:jsize}\\
   \ell_2(m_1n-a)&=s(v\ell_1-u\ell_2+jn),\notag\\
   \ell_1(m_2n-a)&=t(v\ell_1-u\ell_2+kn).                         \label{eq:lift}
\end{align}
Thus the final restrictions are exactly
\begin{equation}\label{eq:last}
       g\ell_2\mid v\ell_1-u\ell_2+jn,\qquad
       g\ell_1\mid v\ell_1-u\ell_2+kn .
\end{equation}
For \eqref{eq:jsize} use $LMg/Q\le4L^2M/N$.
This argument includes primes common to $g$ and $st$.

For clarity, fix $g\le R_0$ and use
$z=(\ell_1,\ell_2,r,j,k)$ for a choice of two distinct
primes $\ell_i\sim L$ and three integers
satisfying the bounds of \eqref{eq:n}, \eqref{eq:jsize}.
Set
\[
       B_z(A)=\beta_{m_1}\overline{\beta_{m_2}}
\]
when $(gst,\ell_1\ell_2)=1$, \eqref{eq:n} gives an integer
$n\in J_N$ coprime to $g$, \eqref{eq:sketch} gives
integers $m_i\in J_M$, and \eqref{eq:last} holds.
Set it to zero otherwise. The conditions $(gst,a)=1$
and $(s,t)=1$ are kept in the sum on $s,t$.
The original and transformed counts agree by
\eqref{eq:lift}, and the integers $r,j,k$ are unique
given $\ell_1,\ell_2,n,m_1,m_2$ and the moduli.

\subsect{Second square}
The remaining contribution to $\cW$ is
$\sum_{g,s,t}\gamma_{gs}\overline{\gamma_{gt}}\sum_z B_z(A)$.
Cauchy in $(g,s,t)$ costs $O(Q^2)$ in the square,
since $\sum_g Y^2\ll Q^2$. Upon expansion use a prime
to indicate the second copy of $z$. Call the pair good when
\begin{equation}\label{eq:roots}
              j/r,\qquad j'/r',\qquad k/r,\qquad k'/r'
\end{equation}
are pairwise distinct. We count the six possible
coincidences before making any approximation.

For given $g,s,t,\ell_1,\ell_2$ there are
$\ll H^2 X^{o(1)}$ choices of $(r,j,k)$, by the divisor
bound on the difference in \eqref{eq:n} followed by
counting the $m_i$ in their progressions.

\begin{itemize}
\item
If $j/r=j'/r'$ then $r\ell'_2m'_1=r'\ell_2m_1$.
Since $(r',\ell'_2)=1$, the prime $\ell'_2$ divides
$\ell_2m_1$. For $k/r=k'/r'$ one has
$\ell'_1\mid\ell_1m_2$.
\item
If $j/r=k'/r'$, then
\[
             r'(t\ell_2m_1+ra)=r s\ell'_1m'_2 .
\]
Indeed $t\ell_2m_1+ra=s(ru+jt)$ by \eqref{eq:A}.
This is nonzero and $\ell'_1$ divides it. The case
$k/r=j'/r'$ follows by exchanging the copies.
\end{itemize}
In each case, once the first copy is fixed, one of the
primes of the other copy has only $X^{o(1)}$ choices.
These four cases cost $O(Q^2L^3H^4 X^{o(1)})$ in the
expanded sum of squares.

\subsect{Coincidences within a copy}
If $j=k$, write $b_i=(m_i n-a)/q_i$.
Equation~\eqref{eq:lift} gives $\ell_2 b_1=\ell_1 b_2$.
Thus $\ell_1\mid b_1\ne0$, since $m_1 n\asymp x$.
There are $O(NQH)$ triples $n,q_1,m_1$. The prime $\ell_1$
now has $X^{o(1)}$ choices. After choosing $\ell_2$ the
modulus $q_2$ belongs to the class
$q_1\ell_1\overline{\ell_2}\bmod n$, with $O(1+Q/N)$
choices, and $m_2$ costs $O(H)$. This fixes $g,s,t,r,j,k$.
The second copy costs at most $L^2H^2X^{o(1)}$.
Including $j'=k'$ gives in total
\[
             \ll Q^2L^3H^4(1+N/Q) X^{o(1)}.
\]

For each good pair put
\[
  \cE_g(z,z')=\sum_{\substack{s,t\sim Y\\(s,t)=(gst,a)=1}}
                         B_z(A)\cl{B_{z'}(A)} .
\]
The two squares give
\begin{equation}\label{eq:result}
 \frac{|S|^4}{x^4}
 \ll X^{8\eta-\lambda+o(1)}
    +\frac{X^{8\eta+o(1)}}{Q^2 L^4}
              \sum_g\sum_{\text{good }(z,z')}|\cE_g(z,z')|.
\end{equation}
In detail the terms discarded before the second square cost
$\ll X^{o(1)}(1+N/Q)^2(1+Q/M)^4/L^2\ll X^{12\eta-2\lambda+o(1)}$.
The coincidences cost
$\ll X^{o(1)}(1+Q/M)^4(1+N/Q)/L$. If $N\le Q$ or $Q\le M$
this is $\ll X^{8\eta-\lambda+o(1)}$. If $M<Q<N$, use
$(Q/M)^4(N/Q)\le (N/M)^4$.

\subsect{A target for one pair}
Since $R_0\ll X^{1.125\lambda}$, the number of ordered
pairs at fixed $g$ is
$\ll X^{2(2+1.125+2\cdot2.125)\lambda}=X^{14.75\lambda}$.
It suffices to show
\begin{equation}\label{eq:goal}
           |\cE_g(z,z')|\ll Y^2 X^{-12\lambda+o(1)}
                                        \qquad((z,z')\ \text{good}).
\end{equation}
Indeed, using $\sum_gY^2\ll Q^2$, the two terms in
\eqref{eq:result} then have exponents
$-0.5\lambda$ and $-0.75\lambda$ up to $o(1)$.
Set
\begin{equation}\label{eq:E}
  K=|a|g\ell_1\ell_2\ell'_1\ell'_2|rr'|\ll X^{6.3125\lambda}.
\end{equation}
Here $g|r|,g|r'|\le R_0$. All arithmetic tests on the
two copies are determined by $A\bmod K$. For instance,
to know $n$ modulo $g\ell_1\ell_2$ it suffices to know its
numerator modulo $|r|g\ell_1\ell_2$. The condition $(s,t)=1$
follows on \eqref{eq:A} from $(a,t)=1$. We impose the
interval conditions separately.

\section{From the determinant to the integral}\label{sec:integral}

Fix a good pair as in \eqref{eq:goal}. In the real coordinates
of Proposition~\ref{prop:matrices} we use $z_0=t/Y$ to
distinguish it from the tuple $z$. Define
\begin{equation}\label{eq:four}
 (A_1,A_2,A_3,A_4)(y)=
 \frac Y M\left(\frac{ry+j}{\ell_2},\
       \frac{r'y+j'}{\ell'_2},\
       \frac{ry+k}{\ell_1},\
       \frac{r'y+k'}{\ell'_1}\right).
\end{equation}

\subsect{Interval boundaries}
Use the determinant $su-tv=a$ and take $t>0$. Smooth each
indicator on
\[
          s/Y,\ t/Y,\ u/t,\ n/N,\ n'/N,\
          m_1/M,\ m'_1/M,\ m_2/M,\ m'_2/M
\]
by convolution with a fixed smooth nonnegative kernel of mass
one scaled to radius $w=X^{-20\lambda}$. This includes the
restriction $0<u/t\le1$ used to choose the representative.
Use the affine expressions for $n,m_i$ with the exact $v$
at this step. The cost at integer matrices is
\begin{equation}\label{eq:edges}
                           \ll Y^2 X^{-17\lambda+o(1)} .
\end{equation}
We detail the count since the intervals may be arbitrarily
short. For $s/Y,t/Y$, one has $O(Y(1+wY))$ matrices in
the boundary strips, since $u$ lies in an interval of
length $O(t)$ and $(s,t)=1$. For an endpoint of $n/N$,
fixing $t$ leaves an interval of length
$O(wN|r|/\ell_1)=O(wY)$ for $s$ by \eqref{eq:n}, and
similarly for $n'/N$. For an endpoint of $u/t$, fixing
$t$ leaves $O(1+wY)$ choices of $u$, each with $O(|a|)$
choices of $s$ since $su\equiv a\bmod t$.
For $m_2/M$ the interval in $u$ has length at most
$O(wM\ell_1/|r|)\ll wY X^{2.125\lambda}$. For $m_1/M$ fix
$s$, count $v$ in the same way, and use $tv\equiv-a\bmod s$
to bound the number of $t$ by $O(|a|)$. The same bounds
hold for the other two forms. Since
$Y\ge N/(4L)\gg X^{1-1.0625\lambda}$ and $|a|\le X^\eta$, this
proves \eqref{eq:edges}, regardless of endpoint conventions.

\subsect{A shift in the real variables}
In the smooth tests and the arguments of $f$ only, replace
$v=(su-a)/t$ by $su/t$. All arithmetic tests on $A\bmod K$
retain the exact $v$. The change in $m_1/M$ is bounded by
\[
               \frac{|ra|}{\ell_2 t M}\ll X^{-2+2\lambda}
\]
and similarly for $m'_1/M$. The first derivative of the
tested weight is $\ll w^{-1}+V+|\theta|$ on the enlarged
support, since each argument is in $[1/2,3]$ there.
Extend the products by zero off the cutoffs. With $O(Y^2)$
matrices, Proposition~\ref{prop:high}'s size condition
bounds the cost by $O(Y^2 X^{-338\lambda})$.

The four arguments, in the order $m_1,m'_1,m_2,m'_2$
and divided by $M$, are now
\[
                  z_0\xi A_1(y),\quad z_0\xi A_2(y),\quad
                  z_0 A_3(y),\quad z_0 A_4(y),
                  \qquad \xi=s/t,\quad y=u/t .
\]
The second and third weights are conjugated. The power in
the product of the four weights is exactly
\begin{equation}\label{eq:phase}
                 \left(\frac{A_1(y)A_4(y)}{A_2(y)A_3(y)}\right)^{i\theta}.
\end{equation}
This expression is used only where each argument is positive.

\subsect{The counting error}
On the support, $\xi,z_0$ lie in fixed positive compact
intervals. Each positive-order derivative of the normalised
arguments of the tests before applying cutoffs and weights
is $O_j(X^{1.25\lambda})$. For $n/N$ use
$YL/N\ll X^{1.125\lambda}$, $|r|\ge1$, and for \eqref{eq:four}
use $Y/M\le X^{2\eta}$ and \eqref{eq:jsize}. By
\eqref{eq:phase} the parameter $\theta$ enters only on
taking $y$ derivatives. For each matrix class take the
product of the smooth tests, the four weights and the
arithmetic indicators. We may therefore apply
Proposition~\ref{prop:matrices} with $K$ from \eqref{eq:E}
and parameters
\[
   U_*=X^{23\lambda}V,\qquad V_*=X^{23\lambda}(V+|\theta|),
                   \qquad H_*=X^{14\lambda}.
\]
Indeed,
\[
   K^{12}U_*^2V_*
       \ll X^{2-(340-12\cdot 6.3125-69)\lambda}
               \ll Y^2 X^{-180\lambda}.
\]
This gives the required margin for $|a|U_* V_*$ since
$|a|\le K$. The two terms inside the parentheses following
$H^2$ in \eqref{eq:mat}, including $K^3$, are at most
$O(X^{-90\lambda})$ and $O(X^{-45\lambda})$, respectively.
Thus the error is $O(Y^2 X^{-14\lambda+o(1)})$.

\subsect{The main integral}
There are at most $K^3$ admissible matrix classes, as in
the zero frequency count in Section~\ref{sec:det}. For
each, put $p=\log(z_0\xi)$ and $q=\log z_0$, so that
\[
        z_0\dd\xi\dd y\dd z_0=e^{p+q}\dd p\dd q\dd y .
\]
The real arguments in logarithmic coordinates are those of
Lemma~\ref{lem:osc}. The roots in \eqref{eq:four} have
opposites given by \eqref{eq:roots}. They are distinct, of
size $O(X^{2.125\lambda})$ and separated by
$\gg X^{-2.25\lambda}$ since their denominators are
$O(X^{1.125\lambda})$. The product of the smooth cutoffs
and the Jacobian has derivatives of order $h\le5$ bounded
by $O(X^{23h\lambda})$.

Remove the frequencies $|\xi|<P_0$ from the first copy of
$F$. By \eqref{eq:small} this costs $O(X^{-40\lambda})$
in the integral since the other three factors are bounded
on the support. The remaining integral is $O(X^{-35\lambda})$
by Lemma~\ref{lem:osc}, with the indicated conjugations and
bounded $L^2$ norms. Multiplying by $c_KY^2/K^3$ and summing
over the classes proves \eqref{eq:goal} with room to spare.
This proves Proposition~\ref{prop:high}.

\section{Returning to the discrete weight}\label{sec:distribution}

\subsect{Smooth version}
We first prove \eqref{eq:balanced} for
\begin{equation}\label{eq:smooth}
 \beta_m=f(m/M),\quad f(u)=u^{i\theta}b(u),\qquad
 |b^{(j)}(u)|\ll_j V^j,\quad V\ge1,\qquad
 V^2(V+|\theta|)\le X^{2-390\lambda}
\end{equation}
on $1/2\le u\le3$, including $j=0$. Define
\[
  I(f)=\int_{J_M/M} f(u)\dd u,\quad
  A_q(\chi)=\sum_{n\in J_N}\alpha_n\chi(n),\qquad
  B_q(\chi)=\sum_{m\in J_M}f(m/M)\chi(m).
\]
We will use
\begin{equation}\label{eq:cycle}
  B_q(\chi)=\ind_{\chi=\chi_0}\frac{\varphi(q)}q M I(f)
                       +O(M X^{-10\eta+o(1)})
\end{equation}
for any $\chi\bmod q$ of conductor $r\le X^\eta$ and
$q\le 2X^{1+\eta}$, where $\chi_0$ is principal.

Write $q=rs$. Expand the condition $(m,s)=1$ by divisors
$e\mid s$ and on $m=ej$ use the primitive character modulo
$r$. For $(e,r)>1$ the term is zero. Otherwise the character
is constant on each of $r$ classes of $j$, giving
progressions of step $D=er$ in $m$. The integrals of the
corresponding sums, formed with density $1/D$ and the
character on each progression, cancel for nonprincipal
characters. For $r=1$ the densities with M\"obius weights
sum to $\varphi(q)/q$.

If $|\theta|\le X^{1-80\lambda}$, the sum on each progression
differs from its integral by $O(V+|\theta|)$ by variation.
The total error is $\ll r\tau(s)(V+|\theta|)$, sufficient
since $V\le X^{2/3}$.
For $|\theta|>X^{1-80\lambda}$, the second derivative in the
progression index of $\theta\log(m/M)$ has magnitude
$\asymp |\theta| D^2/M^2$. The van der Corput second
derivative estimate, followed by
partial summation against $b$, bounds each progression by
\[
             \ll V\left(\sqrt{|\theta|}
                      +\frac M{D\sqrt{|\theta|}}\right).
\]
If $D>M$ or the second derivative exceeds a constant, the
trivial estimate suffices. To recall the derivative test,
on an interval of length $L_1$ with second derivative of constant
sign and size $\asymp\Lambda<1$, the first derivative crosses
$O(1+L_1\Lambda)$ integer neighbourhoods of radius
$\sqrt\Lambda/4$ in the $\e$ convention. Each costs
$O(\Lambda^{-1/2})$ trivially by its length. The intervening
pieces cost the same by the first derivative test for sums,
since the derivative is monotone and stays away from integers.
This gives $O(L_1\sqrt\Lambda+1/\sqrt\Lambda)$.
The same bound for the progression covers the
integral by one integration by parts. The total is
\[
    \ll \tau(s)\left(rV\sqrt{|\theta|}+MV/\sqrt{|\theta|}\right).
\]
Here $rV\sqrt{|\theta|}\le X^{1-195\lambda+\eta}$ and
$V/\sqrt{|\theta|}\le X^{1-195\lambda}/|\theta|<X^{-115\lambda}$.
This proves \eqref{eq:cycle}.

\subsect{Moduli up to $2X^{1-\eta}$}
For $(q,a)=1$ expand \eqref{eq:discrepancy} as
\[
      \frac1{\varphi(q)}\sum_{\chi\ne\chi_0}
                       \cl{\chi(a)}A_q(\chi) B_q(\chi).
\]
For $r\le X^\eta$ there are at most $r$ characters at
each $q=rs$. The trivial estimate for $A_q$, \eqref{eq:cycle}
and the harmonic sum over $s$ give a cost
$\ll x X^{-9\eta+o(1)}$.
For larger conductors take $r\sim F$, cutting dyads at the
thresholds. For fixed $s$ the primitive characters see
sequences with the additional condition of coprimality with
$s$ only. Cauchy's inequality and the multiplicative large
sieve \cite[Theorem 7.13]{IK}, using
$\varphi(rs)^{-1}\le X^{o(1)}/(rs)$ and summing in $s$, give
\begin{align*}
 &\ll X^{o(1)}\frac{\sqrt{MN(M+F^2)(N+F^2)}}F\\
 &\ll X^{o(1)}\left(\frac xF+XF+X\sqrt M+X\sqrt N\right)
 \ll x X^{-\eta+o(1)} ,
\end{align*}
since $X^\eta/2\le F\le 2X^{1-\eta}$.

\subsect{The principal term for larger moduli}
For $q\sim Q$ with $X^{1-\eta}\le Q\le X^{1+\eta}$,
we may restrict $q$ to any subset. Use \eqref{eq:cycle}
for the principal character only. Up to total cost
$O(xX^{-10\eta+o(1)})$ we need the difference
\begin{equation}\label{eq:intmain}
  \sum_{\substack{m\in J_M,n\in J_N\\mn\equiv a\bmod q}}
         \alpha_n f(m/M) - \frac Mq I(f)
              \sum_{\substack{n\in J_N\\(n,q)=1}}\alpha_n .
\end{equation}
It is useful that both parts depend linearly on $f$.

Choose $\psi_0\in C_c^\infty(1/2,3)$ equal to one on
$[3/4,5/2]$. Replace $f$ by $\psi_0 f$ and write
$F(w)=\psi_0(e^w)f(e^w)$ using the original $f$. This has
bounded $L^2$ norm. For $|\theta|\ge \max(V X^{10\lambda},4\pi P_0)$,
$|\theta-2\pi\xi|\ge|\theta|/2$ throughout $|\xi|\le P_0$
for large $X$. Repeated integration by parts gives
$|\wh F(\xi)|\ll_j(V/|\theta|)^j$ there. Taking $j=70$ implies
\eqref{eq:small} while retaining the original $\theta$
in Proposition~\ref{prop:high}.

Otherwise define $F_{\rm lo}$ by the Fourier multiplier
$\psi(\xi/P_0)$ with $\psi$ smooth, supported in $[-2,2]$
and equal to one on $[-1,1]$. Then $F-F_{\rm lo}$ has a
spectral gap on $|\xi|<P_0$. With height zero its derivative
parameter on returning to $u=e^w$ is $V'=\max(V X^{10\lambda},4\pi P_0)$.
Indeed the convolution kernel has bounded $L^1$ norm and we
can differentiate $F$ before convolution. This is admissible
since
\[
       (V')^3\le X^{2-360\lambda}+(4\pi)^3 X^{1950\lambda}
                       \le X^{2-340\lambda}\qquad(X\ \text{large}).
\]
In either case let $F_{\rm hi}$ denote the part satisfying
\eqref{eq:small}. The functions involved are smooth and
rapidly decreasing in $w$, with integrable Fourier transforms.
Proposition~\ref{prop:high} applies to the first sum in
\eqref{eq:intmain} for this part. Its integral in the second
term is $\ll X^{-40\lambda}+P_0^{-1/2}$. Indeed the Fourier
transform of $e^w\ind_{e^w\in J_M/M}$ is
$O((1+|\xi|)^{-1})$. Use \eqref{eq:small} on the low
frequencies and Cauchy's inequality with Plancherel elsewhere.
Thus the high part costs $\ll x X^{-\lambda/8+o(1)}$
in the sum of absolute values.

\subsect{Low frequencies}
The remaining function $F_{\rm lo}(\log u)$, if present,
is bounded and has first derivative $O(P_0)$ on $[1,2]$,
by the $L^1$ norms of the kernel and its derivative. Partial
summation in both terms of \eqref{eq:intmain} reduces the
problem at a cost $O(P_0)$ to the constant weight on each
common subinterval $J\subseteq J_M$. Replacing the length
of $J$ by the number of its integers costs
$O(N X^{o(1)})$ in the sum before this factor.

Complete $m\bmod q$. For each $n$ coprime to $q$ the
zero frequency accounts for this modified reference term,
and what remains is
\[
       \sum_{0<|h|\le q/2}^{\dagger}
               \e_q(ah\bar n)\frac1q\sum_{m\in J}\e_q(-hm)
\]
where the dagger retains only one endpoint if $q$ is even.
The normalised geometric sum is $O(1/|h|)$.
Choose coefficients of modulus at most one on the moduli
realising the absolute values. For fixed $h$ incorporate
the normalised geometric sum and the frequency cutoff into
these coefficients after extracting $1/|h|$. Apply Bettin
and Chandee \cite[Theorem 1]{BCfractions} with numerator
variable supported at $1$, parameter $ah\ne0$, and indices
$n,q$. Since $|ah|\ll X^\eta Q\ll NQ$, their bound is
\begin{align*}
  &\ll X^{o(1)}\sqrt{NQ}
       \big((NQ)^{7/20}(N+Q)^{1/4}
              +(NQ)^{3/8}(N+Q)^{1/8}\big)
       \ll X^{1.951+o(1)} .
\end{align*}
Summing the harmonic weight and using $P_0\le X^{0.040625}$
suffices. This proves \eqref{eq:balanced} under
\eqref{eq:smooth}, since $xX^{-\eta}=x^{1-\delta}$.

\subsect{Discrete approximation}
Extend the values $b_m$ in \eqref{eq:variation} to a step
function of $u$ taking value $b_m$ at $m/M$, constant past
the extreme points. Convolve with a nonnegative smooth kernel
of mass one and radius $1/V$, with $V=W X^{2\eta}$.
The resulting function $b$ has derivatives $O_j(V^j)$ and
\[
    \sum_{m\in I_M}|b(m/M)-b_m|\ll W(1+M/V).
\]
Indeed each jump contributes at only $O(1+M/V)$ sampled
points, by at most its modulus at each. By \eqref{eq:budget},
\[
         V^2(V+|\theta|)\le X^{6\eta} W^2(W+|\theta|)
                   \le X^{2-390\lambda},\qquad W\le X^{2/3}.
\]
Hence \eqref{eq:smooth} holds. For the cost of the approximation
use $\tau(|mn-a|)\le X^{o(1)}$, valid since $mn\asymp x$
and $|a|\le X^\eta$, and $\sum_q1/\varphi(q)\le X^{o(1)}$
in the range in question. The error is
$\ll NX^{o(1)}(W+MX^{-2\eta})$, sufficient for
\eqref{eq:balanced}.

\subsect{Choice of class and region}
Divide each dyad into $J=\lceil x^{\delta/4}\rceil$
consecutive intervals with cardinalities differing by
at most one. A decreasing region is a union of full cells
and parts of $O(J)$ boundary cells. Indeed, in a strip of
rows the left-justified row lengths decrease. The number
of partial cells in that strip is at most two plus the
decrease measured in column indices, and the total decrease
is at most $J$.

For full cells sum \eqref{eq:balanced} over all $J^2$
cells and all the allowed integers $a$. In a partial cell
bound the actual count in modulus by the count on the full
cell with both weights one, times $x^{o(1)}$. Its reference
term, and an absolute bound on the reference for the partial
cell, are $\ll x^{1+o(1)}/(qJ^2)$. Use \eqref{eq:balanced}
with both weights one for the full count error. Sum the
references over only the selected cells at the chosen $a$,
and the errors over all cells and classes. The total cost
is $\ll x^{1+o(1)}/J+J^3 x^{1-\delta+o(1)}$.
This proves \eqref{eq:maximal} and completes
Theorem~\ref{th:balanced}.

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced bilinear
sums in a fixed residue class beyond the square-root level,
without restrictions on the factorization of the modulus.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, drafting, literature searches, code
and internal reviews. The supplement \texttt{InverseChecks.lean}
verifies selected algebraic identities and divisibilities in
Sections~\ref{sec:det}--\ref{sec:amplification}, a rational
version of the cubic evaluation and selected exponent inequalities.
Separate finite tests checked Selberg's identity, the completion
and lift counts at composite moduli and the coincidences of
the forms. Numerical comparisons tested the normalisation in
\eqref{eq:Wh} and \eqref{eq:branches}. These checks do not prove
the spectral or distribution estimates. The proofs are proposed
arguments. No part is claimed to have been verified and understood
by a human.

\end{document}